\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Graph Connectivity: Menger's Theorems, Whitney's Inequality, and 2-Edge-Connected Graphs in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 26, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{MengerConnectivity.lean}, namespace \texttt{MengerConnectivity}) of finite graph connectivity, Menger's edge and vertex theorems, Whitney's inequality, and the classical characterizations of 2-edge-connected graphs. Without Mathlib, \texttt{sorry}, \texttt{native\_decide}, or custom axioms, we machine-check: (i) finite directed and simple undirected graphs on $\mathrm{Fin}\,n$, walks, simple paths, loop erasure, bounded breadth-first reachability, and degree/minimum-degree infrastructure; (ii) unit-capacity arc flows with the no-opposing-arc invariant, the exact flow--cut net-value identity, residual networks, augmenting-path flow incrementation, termination of unit-capacity Ford--Fulkerson, and constructive decomposition of a value-$k$ flow into $k$ pairwise undirected-edge-disjoint simple $s$--$t$ paths; (iii) both the directed and undirected edge-Menger theorems (exact max-path/min-cut duality and threshold iff characterizations) together with the characterization of $k$-edge-connectivity via edge-disjoint paths; (iv) the vertex-splitting reduction from directed edge-Menger yielding the non-adjacent vertex-Menger theorem and the Dirac--Menger--Whitney characterization of $k$-vertex-connectivity via internally vertex-disjoint paths (handling both adjacent and non-adjacent vertex pairs); (v) Whitney's inequality $\kappa(G) \le \lambda(G) \le \delta(G)$ for every nonempty finite simple graph; (vi) characterizations of 2-edge-connected graphs as bridgeless connected graphs, connected graphs in which every edge lies on a simple cycle, and graphs with two edge-disjoint paths between every pair of distinct vertices (plus $\delta(G) \ge 2$); and (vii) equality on complete graphs $K_n$ ($\kappa = \lambda = \delta = n - 1$ for $n \ge 1$), 2-edge-connectivity of all cycles $C_n$ ($n \ge 3$), and explicit strictness witnesses showing $\kappa < \lambda$ (the 5-vertex bowtie graph) and $\lambda < \delta$ (the 6-vertex barbell graph). All 33 audited declarations compile under Lean~4.37.1 with zero warnings, zero errors, zero \texttt{sorry}s, and only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}
Menger's theorem (1927) and Whitney's inequality (1932) are cornerstone results in structural graph theory \cite{menger1927,whitney1932,diestel2017,west2001}. Menger's theorem establishes exact min-max duality between the maximum number of pairwise disjoint paths joining two vertices and the minimum size of a separating set of edges or vertices, while Whitney's inequality relates vertex connectivity $\kappa(G)$, edge connectivity $\lambda(G)$, and minimum degree $\delta(G)$ via $\kappa(G) \le \lambda(G) \le \delta(G)$.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{MengerConnectivity.lean}, namespace \texttt{MengerConnectivity}, 3{,}775 lines, 166{,}987 bytes). Built solely on Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms---every definition and theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021}. The complete verification transcript and \texttt{\#print axioms} audit of all 33 key declarations are archived verbatim in \texttt{anc/verification.log}.

\section{Graphs, Paths, Loop Erasure, and Reachability}

We represent vertex sets as $\mathrm{Fin}\,n$ with a canonical duplicate-free enumeration \texttt{allVerts n} of length $n$ (\texttt{length\_allVerts}, \texttt{mem\_allVerts}, \texttt{nodup\_allVerts}) and ordered vertex pairs via \texttt{allPairs n} (\texttt{mem\_allPairs}, \texttt{nodup\_allPairs}). Finite integer sums over lists and $\mathrm{Fin}\,n$ (\texttt{listSumInt}, \texttt{sumFin}) are constructed directly, along with subset-cardinality bounds (\texttt{length\_le\_of\_subset\_nodup}, \texttt{nodup\_length\_le\_fin}) and indicator summation lemmas (\texttt{sumFin\_indicator}, \texttt{sumFin\_pair\_indicator}).

A loopless directed graph (\texttt{DirGraph n}) carries a Boolean adjacency predicate $\mathrm{adj} : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathrm{Bool}$ with $\mathrm{adj}(v, v) = \mathrm{false}$. A finite simple undirected graph (\texttt{SimpleGraph n}) additionally satisfies symmetry $\mathrm{adj}(u, v) = \mathrm{adj}(v, u)$ and embeds canonically as a symmetric directed graph (\texttt{SimpleGraph.toDir}). Vertex degree $\deg_G(v)$ (\texttt{SimpleGraph.deg}) counts neighbors in \texttt{allVerts n}, and minimum degree $\delta(G)$ (\texttt{SimpleGraph.minDeg}) satisfies $\delta(G) \le \deg_G(v)$ for all $v$ (\texttt{minDeg\_le\_deg}) and is attained whenever $n > 0$ (\texttt{exists\_deg\_eq\_minDeg}).

Walks (\texttt{IsWalk adj w}) are nonempty lists of vertices with consecutive adjacent pairs; simple paths from $s$ to $t$ (\texttt{IsPathFromTo adj s t p}) are duplicate-free walks with head~$s$ and last~$t$. The recursive loop-erasure operator \texttt{eraseLoops} removes repeated vertices via \texttt{dropWhile}, preserving head, last, and walk adjacency.

\begin{lemma}[Loop Erasure and Reachability]
Let $\mathrm{adj} : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathrm{Bool}$ and $s, t \in \mathrm{Fin}\,n$.
\begin{enumerate}
\item For any walk $w$ with head $s$ and last $t$, $\mathrm{eraseLoops}(w)$ is a simple path from $s$ to $t$ (\texttt{eraseLoops\_isPath}).
\item Let \texttt{reachSet adj s} denote the $n$-step breadth-first reachability closure starting from $\{s\}$. Then $\mathrm{reachSet}(\mathrm{adj}, s, t) = \mathrm{true}$ if and only if there exists a simple path from $s$ to $t$ in $\mathrm{adj}$ (\texttt{reachSet\_iff\_path}). Moreover, $\mathrm{reachSet}(\mathrm{adj}, s)$ is closed under outgoing edges (\texttt{reachSet\_closed}).
\end{enumerate}
\end{lemma}

\section{Unit-Capacity Flows and Flow Decomposition}

To prove both directed and undirected edge-Menger theorems in a unified framework, we formalize unit-capacity arc flows on any loopless directed graph $D = (\mathrm{Fin}\,n, \mathrm{adj})$ with terminals $s, t$.

\begin{definition}[Unit-Capacity Flow]
A \texttt{UnitFlow D s t} is a Boolean arc indicator $f : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathrm{Bool}$ satisfying:
\begin{enumerate}
\item \textbf{Validity:} $f(u, v) = \mathrm{true} \implies D.\mathrm{adj}(u, v) = \mathrm{true}$.
\item \textbf{No opposing arcs:} $\neg(f(u, v) \wedge f(v, u))$ for all $u, v$.
\item \textbf{Conservation:} $\sum_u f(v, u) = \sum_u f(u, v)$ for all $v \notin \{s, t\}$.
\end{enumerate}
The \emph{net flow} at $v$ is $\mathrm{netFlow}(f, v) := \mathrm{outFlow}(f, v) - \mathrm{inFlow}(f, v)$, and the \emph{flow value} is $\mathrm{flowVal}(f) := \mathrm{netFlow}(f, s)$.
\end{definition}

For any vertex set $S : \mathrm{Fin}\,n \to \mathrm{Bool}$, let $\mathrm{dirCutSize}(D, S)$ count directed arcs $(u, v)$ with $u \in S$ and $v \notin S$.

\begin{theorem}[Flow--Cut Identity and Unit Ford--Fulkerson]
Let $D$ be a loopless directed graph on $\mathrm{Fin}\,n$ and let $s \ne t$.
\begin{enumerate}
\item \textbf{Flow--Cut Identity:} For any unit flow $f$ and cut $S$ with $s \in S, t \notin S$,
\[
\mathrm{flowVal}(f) = \sum_{u \in S,\, v \notin S} f(u, v) - \sum_{u \in S,\, v \notin S} f(v, u) \qquad (\texttt{flow\_cut\_identity}),
\]
and consequently $\mathrm{flowVal}(f) \le \mathrm{dirCutSize}(D, S)$ (\texttt{flowVal\_le\_dirCutSize}).
\item \textbf{Augmenting Step:} Define the residual graph $\mathrm{resAdj}(D, f)(u, v) := (D.\mathrm{adj}(u, v) \wedge \neg f(u, v)) \vee f(v, u)$. Given any simple residual path $p$ from $s$ to $t$, updating each step $(u, v)$ by canceling $f(v, u)$ if active and otherwise setting $f(u, v) = \mathrm{true}$ (\texttt{augEdge}, \texttt{augPathFn}) preserves validity, the no-opposing-arc invariant, and conservation, and yields a unit flow $f'$ with $\mathrm{flowVal}(f') = \mathrm{flowVal}(f) + 1$ (\texttt{augment\_flowVal\_succ}).
\item \textbf{Termination and Optimality:} When $t$ is unreachable from $s$ in $\mathrm{resAdj}(D, f)$, the reachable set $S = \mathrm{reachSet}(\mathrm{resAdj}(D, f), s)$ satisfies $\mathrm{dirCutSize}(D, S) = \mathrm{flowVal}(f)$ (\texttt{no\_resPath\_cut\_eq}). Since $\mathrm{flowVal}(f) \le n$ (\texttt{flowVal\_le\_n}), iterating from the zero flow terminates in at most $n$ steps at a pair $(f, S)$ with $\mathrm{flowVal}(f) = \mathrm{dirCutSize}(D, S)$ (\texttt{max\_unit\_flow\_eq\_min\_dirCut}).
\end{enumerate}
\end{theorem}

The no-opposing-arc invariant is crucial for undirected graphs: it guarantees that an active flow never uses both orientations $(u, v)$ and $(v, u)$ of an undirected edge.

\begin{theorem}[Flow Decomposition]
If $f$ is a \texttt{UnitFlow D s t} with $s \ne t$ and $\mathrm{flowVal}(f) = k \in \mathbb{N}$, then there exists a list of $k$ simple $s$--$t$ paths in $D$ that are pairwise undirected-edge-disjoint (no two paths share an edge in either orientation) (\texttt{decompose\_flow\_to\_paths}).
\end{theorem}
\begin{proof}
By induction on $k$, maintaining the stronger invariant that every extracted path uses only active arcs of $f$ (\texttt{decompose\_flow\_to\_paths\_aux}). For $k + 1$, positivity of $\mathrm{flowVal}(f)$ implies $t$ is reachable from $s$ along active arcs (\texttt{active\_path\_of\_pos\_flow}); removing that simple path (\texttt{remPath}) preserves validity, no-opposing-arcs, and conservation while dropping the flow value to $k$. Because $f$ has no opposing active arcs, the removed path is undirected-edge-disjoint from every path subsequently extracted from the residual flow.
\end{proof}

\section{Edge-Menger Theorems and $k$-Edge-Connectivity}

A list $F$ of directed pairs is a \emph{directed $s$--$t$ edge cut} (\texttt{IsDirEdgeCut D s t F}) if every simple $s$--$t$ path in $D$ contains an arc in $F$; it is an \emph{undirected $s$--$t$ edge cut} in $G$ (\texttt{IsUndirEdgeCut G s t F}) if every simple $s$--$t$ path contains an edge $(u, v)$ with $(u, v) \in F$ or $(v, u) \in F$. Weak duality (\texttt{dir\_edge\_weak\_duality}, \texttt{edge\_weak\_duality}) shows by induction and list erasure that any family of pairwise edge-disjoint $s$--$t$ paths has size at most $|F|$.

\begin{theorem}[Directed and Undirected Edge-Menger Theorems]
\begin{enumerate}
\item For any \texttt{DirGraph n} $D$ and $s \ne t$, there exist $k \in \mathbb{N}$, a list of $k$ simple $s$--$t$ paths (both arc-disjoint and pairwise undirected-edge-disjoint), and a directed $s$--$t$ edge cut $F$ of size $k$ achieving exact min-max duality (\texttt{edge\_menger\_directed}). Equivalently, $k$ arc-disjoint (or edge-disjoint) $s$--$t$ paths exist if and only if every directed $s$--$t$ edge cut has size at least $k$ (\texttt{edge\_menger\_directed\_ge\_iff}).
\item For any \texttt{SimpleGraph n} $G$ and $s \ne t$, there exist $k \in \mathbb{N}$, a list of $k$ pairwise undirected-edge-disjoint simple $s$--$t$ paths, and an undirected $s$--$t$ edge cut $F$ of size $k$ such that every edge-disjoint family has size $\le k$ and every undirected edge cut has size $\ge k$ (\texttt{edge\_menger}). Equivalently, $k$ edge-disjoint simple $s$--$t$ paths exist if and only if every undirected $s$--$t$ edge cut has size at least $k$ (\texttt{edge\_menger\_ge\_iff}).
\end{enumerate}
\end{theorem}

Let \texttt{delEdgesAdj G F} delete all undirected edges in $F$ from $G$. We say $G$ is \emph{$k$-edge-connected} (\texttt{IsKEdgeConnected G k}) if $k = 0$, or if $k < n$ and deleting any fewer than $k$ edges leaves $G$ connected.

\begin{theorem}[Characterization of $k$-Edge-Connectivity]
For any \texttt{SimpleGraph n} $G$ and any $k \ge 1$, $G$ is $k$-edge-connected if and only if $k < n$ and every pair of distinct vertices $s \ne t$ is joined by $k$ pairwise edge-disjoint simple paths (\texttt{isKEdgeConnected\_iff\_edgeDisjointPaths}).
\end{theorem}

\section{Vertex-Menger Theorem via Vertex Splitting}

Given a simple graph $G$ on $\mathrm{Fin}\,n$, construct the split directed graph $\mathrm{splitDir}(G)$ on $\mathrm{Fin}\,(2n)$ by replacing each vertex $v$ with two vertices $\mathrm{inV}(v) := 2v$ and $\mathrm{outV}(v) := 2v + 1$, adding the internal arc $\mathrm{inV}(v) \to \mathrm{outV}(v)$ for every $v$, and adding the external arc $\mathrm{outV}(u) \to \mathrm{inV}(v)$ whenever $G.\mathrm{adj}(u, v) = \mathrm{true}$. Thus every $\mathrm{inV}(v)$ has unique out-neighbor $\mathrm{outV}(v)$ (\texttt{splitDir\_succ\_of\_in}), and every out-neighbor of $\mathrm{outV}(u)$ has the form $\mathrm{inV}(v)$ with $G.\mathrm{adj}(u, v) = \mathrm{true}$ (\texttt{splitDir\_succ\_of\_out}).

A list $X$ of vertices is an \emph{$s$--$t$ vertex separator} (\texttt{IsVertexSep G s t X}) if $s, t \notin X$ and every simple $s$--$t$ path contains a vertex of $X$. Two $s$--$t$ paths are \emph{internally vertex-disjoint} (\texttt{IntVertDisjoint s t}) if they share no vertex outside $\{s, t\}$.

\begin{lemma}[Vertex-Splitting Reduction]
Let $G$ be a simple graph on $\mathrm{Fin}\,n$ and let $s, t$ be distinct non-adjacent vertices ($G.\mathrm{adj}(s, t) = \mathrm{false}$).
\begin{enumerate}
\item Every directed $\mathrm{outV}(s)$--$\mathrm{inV}(t)$ edge cut $F$ in $\mathrm{splitDir}(G)$ yields an $s$--$t$ vertex separator $X$ in $G$ with $|X| \le |F|$ (\texttt{splitCut\_to\_vertexSep}).
\item Every family of $m$ arc-disjoint simple $\mathrm{outV}(s)$--$\mathrm{inV}(t)$ paths in $\mathrm{splitDir}(G)$ projects via \texttt{projSplitPath} to $m$ pairwise internally vertex-disjoint simple $s$--$t$ paths in $G$ (\texttt{splitPaths\_to\_vertexDisjointPaths}).
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1), map each arc in $F$ via \texttt{splitEdgeToVert} to an endpoint's underlying vertex outside $\{s, t\}$: internal arcs $(\mathrm{inV}(v), \mathrm{outV}(v))$ map to $v$, and external arcs $(\mathrm{outV}(u), \mathrm{inV}(v))$ map to $u$ if $u \notin \{s, t\}$ and otherwise to $v$ (non-adjacency rules out $(u, v) = (s, t)$). Lifting any simple $s$--$t$ path in $G$ to $\mathrm{splitDir}(G)$ via \texttt{liftPath} proves that the image separates $s$ from $t$. For~(2), the unique-out-neighbor property forces any shared internal vertex $v \notin \{s, t\}$ of two projected paths to contribute the shared internal arc $(\mathrm{inV}(v), \mathrm{outV}(v))$, contradicting arc-disjointness.
\end{proof}

Combining this reduction with \texttt{edge\_menger\_directed} and vertex weak duality (\texttt{vertex\_weak\_duality}) yields the vertex version of Menger's theorem.

\begin{theorem}[Vertex-Menger Theorem for Non-Adjacent Pairs]
For any \texttt{SimpleGraph n} $G$ and distinct non-adjacent vertices $s, t$, there exist $k \in \mathbb{N}$, a list of $k$ pairwise internally vertex-disjoint simple $s$--$t$ paths, and an $s$--$t$ vertex separator $X$ of size $k$ achieving exact min-max duality (\texttt{vertex\_menger\_nonadj}). Equivalently, $k$ internally vertex-disjoint $s$--$t$ paths exist if and only if every $s$--$t$ vertex separator has size at least $k$ (\texttt{vertex\_menger\_nonadj\_ge\_iff}).
\end{theorem}

Define $G$ to be \emph{$k$-vertex-connected} (\texttt{IsKVertexConnected G k}) if $k = 0$, or if $k < n$ and deleting any fewer than $k$ vertices leaves the remaining graph connected.

\begin{theorem}[Dirac--Menger--Whitney Characterization of $k$-Vertex-Connectivity]
For any \texttt{SimpleGraph n} $G$ and any $k \ge 1$, $G$ is $k$-vertex-connected if and only if $k < n$ and every pair of distinct vertices $s \ne t$ is joined by $k$ pairwise internally vertex-disjoint simple paths (\texttt{isKVertexConnected\_iff\_vertexDisjointPaths}).
\end{theorem}
\begin{proof}
Sufficiency follows immediately from \texttt{vertex\_weak\_duality}. For necessity, non-adjacent pairs follow directly from \texttt{vertex\_menger\_nonadj\_ge\_iff}. If $s$ and $t$ are adjacent, delete the edge $\{s, t\}$ to form $G'$; since $n > k$, any $s$--$t$ vertex separator $X$ in $G'$ of size $\le k - 2$ misses some vertex $w \notin X \cup \{s, t\}$, and connectivity after removing $X \cup \{t\}$ and $X \cup \{s\}$ connects $s$ to $w$ and $w$ to $t$ in $G' - X$, a contradiction. Applying \texttt{vertex\_menger\_nonadj\_ge\_iff} to $G'$ with parameter $k - 1$ and adding the direct edge $[s, t]$ produces $k$ internally vertex-disjoint simple $s$--$t$ paths in $G$.
\end{proof}

\section{Whitney's Inequality}

Define the edge connectivity $\lambda(G)$ (\texttt{edgeConn G}) and vertex connectivity $\kappa(G)$ (\texttt{vertexConn G}) as the largest $k \le n$ satisfying \texttt{IsKEdgeConnected G k} and \texttt{IsKVertexConnected G k}, respectively, using classical choice (\texttt{maxSat}). Both satisfy exact iff characterizations of $k \le \lambda(G)$, $k \le \kappa(G)$, $\lambda(G) = k$, and $\kappa(G) = k$.

\begin{theorem}[Whitney's Inequality]
For every nonempty finite simple graph $G$ on $\mathrm{Fin}\,n$ ($n > 0$),
\[
\kappa(G) \le \lambda(G) \le \delta(G) \qquad (\texttt{whitney\_inequality}).
\]
\end{theorem}
\begin{proof}
For $\lambda(G) \le \delta(G)$ (\texttt{edgeConn\_le\_minDeg}), choose $v$ with $\deg_G(v) = \delta(G)$; deleting all $\delta(G)$ edges incident to $v$ disconnects $v$ from every other vertex (\texttt{isKEdgeConnected\_le\_deg}). For $\kappa(G) \le \lambda(G)$ (\texttt{vertexConn\_le\_edgeConn}), the proof of \texttt{isKVertexConnected\_iff\_vertexDisjointPaths} produces, for every distinct pair $s \ne t$ in a $k$-vertex-connected graph, $k$ internally vertex-disjoint paths of which at most one is the direct edge $[s, t]$ (\texttt{kVertexConnected\_has\_both\_disjoint\_paths}). By \texttt{intVertDisjoint\_imp\_edgeDisjoint}, these paths are automatically pairwise edge-disjoint, so $G$ is $k$-edge-connected (\texttt{isKVertexConnected\_imp\_isKEdgeConnected}) by \texttt{isKEdgeConnected\_iff\_edgeDisjointPaths}.
\end{proof}

\section{Characterization of 2-Edge-Connected Graphs}

An edge $\{u, v\}$ of $G$ is a \emph{bridge} (\texttt{IsBridge G u v}) if removing it disconnects $u$ from $v$; it \emph{lies on a simple cycle} (\texttt{OnCycle G u v}) if there is a simple $u$--$v$ path in $G \setminus \{u, v\}$.

\begin{theorem}[Characterizations of 2-Edge-Connected Graphs]
Let $G$ be a simple graph on $\mathrm{Fin}\,n$.
\begin{enumerate}
\item An edge $\{u, v\}$ of $G$ is not a bridge if and only if it lies on a simple cycle (\texttt{not\_isBridge\_iff\_on\_cycle}).
\item Every 2-edge-connected graph satisfies $\deg_G(v) \ge 2$ for all $v$ (\texttt{twoEdgeConnected\_minDeg\_ge\_two}).
\item For $n \ge 2$, the following are equivalent:
\begin{itemize}
\item $G$ is 2-edge-connected (\texttt{IsKEdgeConnected G 2});
\item $G$ is connected and bridgeless (\texttt{isTwoEdgeConnected\_iff\_bridgeless});
\item $G$ is connected and every edge lies on a simple cycle (\texttt{isTwoEdgeConnected\_iff\_every\_edge\_on\_cycle}).
\end{itemize}
\item For $n \ge 3$, $G$ is 2-edge-connected if and only if every pair of distinct vertices is joined by two edge-disjoint simple paths (\texttt{isTwoEdgeConnected\_iff\_two\_edgeDisjointPaths}).
\end{enumerate}
\end{theorem}
\begin{proof}
Part~(1) is immediate from \texttt{reachSet\_iff\_path}. In~(3), if $G$ is connected and bridgeless with $n \ge 2$, every vertex $v$ has a neighbor $u$, and the cycle containing $\{v, u\}$ provides a second distinct neighbor $u' \ne u$, giving $\deg_G(v) \ge 2$ and hence $n \ge 3$ automatically. Removing any single edge $\{u, v\}$ leaves the graph connected by replacing occurrences of $\{u, v\}$ along walks with a detour path in $G \setminus \{u, v\}$ (\texttt{delEdge\_connected\_of\_uv\_reach}). Part~(4) specializes \texttt{isKEdgeConnected\_iff\_edgeDisjointPaths} to $k = 2$.
\end{proof}

\section{Classical Families and Strictness Witnesses}

We instantiate four families illustrating both tightness and strictness in Whitney's inequality:
\begin{itemize}
\item \textbf{Complete graphs $K_n$ ($n \ge 1$):} $\kappa(K_n) = \lambda(K_n) = \delta(K_n) = n - 1$ (\texttt{completeGraph\_whitney\_eq}).
\item \textbf{Cycle graphs $C_n$ ($n \ge 3$):} $C_n$ is 2-edge-connected (\texttt{cycleGraph\_twoEdgeConnected}), proved by constructing the complementary arc of length $n - 1$ after removing any cycle edge.
\item \textbf{Bowtie graph ($n = 5$):} Two triangles $\{0,1,2\}$ and $\{0,3,4\}$ sharing cut-vertex $0$ satisfy $\kappa = 1 < \lambda = 2 = \delta$ (\texttt{bowtie\_kappa\_lt\_lambda}), verified by Lean's kernel via \texttt{decide} (no \texttt{native\_decide}).
\item \textbf{Barbell graph ($n = 6$):} Two triangles $\{0,1,2\}$ and $\{3,4,5\}$ joined by bridge $\{2,3\}$ satisfy $\kappa = 1 = \lambda < \delta = 2$ (\texttt{barbell\_lambda\_lt\_delta}), likewise verified via \texttt{decide}.
\end{itemize}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{MengerConnectivity.lean} (3{,}775 lines, 166{,}987 bytes) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists all 33 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}; every single declaration depends solely on the three standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Loop erasure yields path & \texttt{eraseLoops\_isPath} & \texttt{propext, Classical.choice, Quot.sound} \\
Reachability iff path & \texttt{reachSet\_iff\_path} & \texttt{propext, Classical.choice, Quot.sound} \\
Flow--cut identity & \texttt{flow\_cut\_identity} & \texttt{propext, Classical.choice, Quot.sound} \\
Flow $\le$ cut size & \texttt{flowVal\_le\_dirCutSize} & \texttt{propext, Classical.choice, Quot.sound} \\
Augmentation step & \texttt{augment\_flowVal\_succ} & \texttt{propext, Classical.choice, Quot.sound} \\
Tight cut when saturated & \texttt{no\_resPath\_cut\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Max unit flow = min cut & \texttt{max\_unit\_flow\_eq\_min\_dirCut} & \texttt{propext, Classical.choice, Quot.sound} \\
Flow decomposition & \texttt{decompose\_flow\_to\_paths} & \texttt{propext, Classical.choice, Quot.sound} \\
Edge weak duality & \texttt{edge\_weak\_duality} & \texttt{propext, Classical.choice, Quot.sound} \\
Directed edge-Menger & \texttt{edge\_menger\_directed} & \texttt{propext, Classical.choice, Quot.sound} \\
Directed edge-Menger iff & \texttt{edge\_menger\_directed\_ge\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Undirected edge-Menger & \texttt{edge\_menger} & \texttt{propext, Classical.choice, Quot.sound} \\
Undirected edge-Menger iff & \texttt{edge\_menger\_ge\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Split cut $\to$ vertex sep. & \texttt{splitCut\_to\_vertexSep} & \texttt{propext, Classical.choice, Quot.sound} \\
Split paths $\to$ v.-disj. & \texttt{splitPaths\_to\_vertexDisjointPaths} & \texttt{propext, Classical.choice, Quot.sound} \\
Vertex weak duality & \texttt{vertex\_weak\_duality} & \texttt{propext, Classical.choice, Quot.sound} \\
Vertex-Menger (non-adj.) & \texttt{vertex\_menger\_nonadj} & \texttt{propext, Classical.choice, Quot.sound} \\
Vertex-Menger iff & \texttt{vertex\_menger\_nonadj\_ge\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
$k$-edge-conn.\ iff paths & \texttt{isKEdgeConnected\_iff\_edgeDisjointPaths} & \texttt{propext, Classical.choice, Quot.sound} \\
$k$-vertex-conn.\ iff paths & \texttt{isKVertexConnected\_iff\_vertexDisjointPaths} & \texttt{propext, Classical.choice, Quot.sound} \\
$k$-v.-conn. $\Rightarrow$ $k$-e.-conn. & \texttt{isKVertexConnected\_imp\_isKEdgeConnected} & \texttt{propext, Classical.choice, Quot.sound} \\
$\lambda(G) \le \delta(G)$ & \texttt{edgeConn\_le\_minDeg} & \texttt{propext, Classical.choice, Quot.sound} \\
$\kappa(G) \le \lambda(G)$ & \texttt{vertexConn\_le\_edgeConn} & \texttt{propext, Classical.choice, Quot.sound} \\
Whitney's inequality & \texttt{whitney\_inequality} & \texttt{propext, Classical.choice, Quot.sound} \\
Non-bridge iff on cycle & \texttt{not\_isBridge\_iff\_on\_cycle} & \texttt{propext, Classical.choice, Quot.sound} \\
2-e.-conn.\ iff bridgeless & \texttt{isTwoEdgeConnected\_iff\_bridgeless} & \texttt{propext, Classical.choice, Quot.sound} \\
2-e.-conn.\ iff edge on cycle & \texttt{isTwoEdgeConnected\_iff\_every\_edge\_on\_cycle} & \texttt{propext, Classical.choice, Quot.sound} \\
2-e.-conn.\ iff 2 paths & \texttt{isTwoEdgeConnected\_iff\_two\_edgeDisjointPaths} & \texttt{propext, Classical.choice, Quot.sound} \\
2-e.-conn. $\Rightarrow$ $\deg \ge 2$ & \texttt{twoEdgeConnected\_minDeg\_ge\_two} & \texttt{propext, Classical.choice, Quot.sound} \\
$K_n$: $\kappa = \lambda = \delta = n-1$ & \texttt{completeGraph\_whitney\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
$C_n$ is 2-edge-connected & \texttt{cycleGraph\_twoEdgeConnected} & \texttt{propext, Classical.choice, Quot.sound} \\
Bowtie: $\kappa=1 < \lambda=2$ & \texttt{bowtie\_kappa\_lt\_lambda} & \texttt{propext, Classical.choice, Quot.sound} \\
Barbell: $\lambda=1 < \delta=2$ & \texttt{barbell\_lambda\_lt\_delta} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of all 33 audited declarations in \texttt{MengerConnectivity.lean} (namespace \texttt{MengerConnectivity}; full log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}